\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.09in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{sea}{RGB}{0,92,89}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={One subspace detects a hidden rational function},
pdfauthor={Michael J Reale, Ph.D.},
pdfsubject={Graviterra. A projective code for the Gaussian shear.}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\im}{\operatorname{im}}
\newcommand{\graph}{\operatorname{graph}}
\newcommand{\U}{\mathcal U}
\newcommand{\D}{\mathcal D}
\title{\vspace{-2em}\bfseries One subspace detects a hidden\\ rational function}
\author{Michael J Reale, Ph.D. \quad {\small AI assistance from ChatGPT Astra}\\[4pt]
{\normalsize Graviterra}}
\date{December 23, 2026}
\begin{document}
\maketitle
\begin{abstract}
In the seven-reading Gaussian geometry a shear $U$ acts invisibly on
all the prescribed subspaces. So does every nonzero rational function
of $U$ over the dyadic field. We construct a single additional subspace
$S$ of normalized rank $1/2$ whose images under those functions recover
the function up to multiplication by a constant. Distinct images are
complementary, at distance one. At every prescribed rank between zero and
one there is an observation equidistant from all images at distance $1/2$.
The construction uses the two identical halves of one tensor slot and
the substitution $t\mapsto t^3$. We also give a finite bound on the number
of shear powers that one observation can separate.
\end{abstract}

\section{What is measured}

Consider the two operations $I$ and $U$. If both preserve each observed
subspace, looking at any number of their images of those subspaces
leaves the operations indistinguishable. An extra observation can change
this even if its numerical rank is already familiar. The experimental
output in this paper is the \emph{image subspace} of one fixed input.
The rank of that image alone is always $1/2$.

Here is the algebra behind the construction. Let $K$ be a field.
Suppose $K(t)$ acts by a unital field homomorphism into the additive
endomorphisms of a nonzero space $W$. Write $F(U)$ for the image of $F$,
where $U$ is the action of the variable. Take a direct sum
$W=W_0\oplus W_1$ of nonzero invariant subspaces for this field, with
restrictions $U_i$. Suppose there is a $K$-linear isomorphism
$T:W_0\to W_1$ satisfying
\begin{equation}\label{eq:cube}
                   T U_0=U_1^3 T.
\end{equation}
The space can have infinite dimension over $K$. We will measure its
subspaces by a normalized rank, specified below.

\begin{theorem}\label{thm:graph}
Put $S=\graph T$ and $C_F=F(U)S$ for $F\in K(t)^\times$. Then
\[
 C_F=C_G\ \Longleftrightarrow\ F/G\in K^\times.
\]
Otherwise $C_F\cap C_G=0$ and $C_F+C_G=W$.
More generally the conclusion holds with any integer exponent $e>1$
in place of $3$ in \eqref{eq:cube}.
\end{theorem}
\begin{proof}
Let $\sigma F(t)=F(t^e)$. The identity $T F(U_0)=(\sigma F)(U_1)T$
holds for constants and the variable, is closed under addition and
multiplication and passes to inverses of nonzero elements. Consequently
\begin{equation}\label{eq:slope}
 C_F=\graph\big(F(U_1)T F(U_0)^{-1}\big)
     =\graph\big((F/\sigma F)(U_1)T\big).
\end{equation}
Two slopes agree exactly when $H=F/G$ satisfies $\sigma H=H$.
Write $H=P/Q$ in reduced form. Substitution preserves coprimality by
substituting in a B\'ezout identity. Thus the maximum degree of numerator
and denominator is multiplied by $e$, even in positive characteristic.
A fixed nonzero function is constant.

For distinct slopes $A,B:W_0\to W_1$, their difference is a nonzero
field action followed in composition with $T$, hence invertible.
A common graph vector therefore vanishes. To express $(x,y)$ as a sum
of two graph vectors, solve $(A-B)z=y-Bx$ and take the two first
coordinates $z$ and $x-z$.
\end{proof}

For example $F=t^a$ has slope $U_1^{-2a}T$ in the cubic case.
Thus the identity and the shear already give complementary answers.
The quotient by constants is forced since $S$ itself is $K$-linear.

\section{Realization on the seven-reading space}\label{sec:model}

We specify the imported hypotheses to separate the algebra of the
sensor from the analytic result that makes an entire field invisible.
At depth $N\ge1$ put
\[
 R_N=\Z/2^N\Z,\quad B_N=\bigwedge\nolimits^* R_N^3,\quad
 m=2N^4,\quad \Gamma=\operatorname{GL}(3,\mathbb F_2),\quad
 E_N=\prod_{\gamma\in\Gamma} B_N^{\otimes_{R_N} m}.
\]
There are 168 frames. A basis $v,f,r_0$ gives the eight occupancy
monomials for each exterior slot. Let $U_N$ use the exterior action of
$v\mapsto v+2f$, with $f,r_0$ fixed, on every slot of every frame.

Fix an ultrafilter $\U$ containing the tails of the positive integers.
Use sequences of functions $x_N:E_N^N\to E_N$ modulo sequences for which
$\lim_{\U}\log|\im x_N|/\log|E_N|=0$. Write $W$ for the quotient.
An arithmetic label $\widehat P$ consists of the classes admitting
representatives in submodules $P_N$ at all depths. In any fixed finite
arity use
\[
   r(\widehat P)=\lim_{\U}\frac{\log|P_N|}{\log|E_N|},
   \qquad d(X,Y)=r(X)+r(Y)-2r(X\cap Y).
\]
Stage maps act by postcomposition and give maps with arithmetic graphs.
We call such a graph, or more generally any arithmetic graph of an
endomorphism, a labeled operator.

The old diagram $\D$ includes the designated cuts and frame selectors.
In each frame a cut spans tensor basis words $w$ whose centered
occupancies satisfy
\[
 m^{-1/2}\sum_{s=1}^m\sum_{\ell=1}^3 a_\ell(2w_{s\ell}-1)\ge b .
\]
The same choice of basis change on the eight-dimensional slot is
used in all slots within a frame. Bases, real weights and thresholds may
vary by frame and depth. A selector places the zero map or one designated
input frame in each output frame. Close the cuts and selector graphs
under finite rational linear constructions on tuples and rank limits,
as in \cite{exchange}. This larger family contains the physical reports.

\paragraph{Imported results.}
We use the rank and field theorems of \cite{exchange,archive}.
Arithmetic labels are rational subspaces, rank is modular with
$r(W)=1$, labeled isomorphisms preserve rank, and $d$ is a metric.
The induced $U$ is the variable of a field action of $\Q_2(t)$ by
labeled operators. Each nonzero element preserves every old predicate
setwise, acting in each coordinate. The same holds on restriction to
$\Q(t)$. For the general coefficient statement one fixes a field
action on $W$ whose elements belong to the center of the ambient
arithmetic operator table. The central extension theorem gives a
corresponding $K(t)$ action with these properties. In particular its
constants commute with every labeled operator used below. These
inputs concern the original arithmetic realization. No classification
of all possible coefficient fields is needed.

\subsection{Two halves inside each frame}

Order the exterior monomials according to the absence or presence of
$r_0$, writing it last in each product. This gives two identical copies
of the four monomials in $v,f$. In the outermost slot alone take these
two halves. Use the choice in every frame to obtain projection $P_N$
onto the first half and an interchange $J_N$. Both commute with $U_N$.
In particular the construction requires no pairing of frames.

Let $D_N$ act in all slots by the exterior lift of
\[
                  v\longmapsto v,\qquad f\longmapsto3f,
                       \qquad r_0\longmapsto r_0 .
\]
The factor 3 is a unit at every depth. Checking on the three generators
gives $D_NU_N=U_N^3D_N$. Exterior and tensor powers preserve this
identity. Also $D_N$ commutes with $P_N$. All identities pass to the
quotient. Set $W_0=PW$, $W_1=(1-P)W$ and $T=D J|_{W_0}$.
The halves have rank $1/2$ by the interchange, and $T$ is an
isomorphism to the second half satisfying \eqref{eq:cube}. Since $P$
commutes with the constants and the variable, both halves are invariant
under all rational functions, including inverses. The sensor is the
single arithmetic label
\[
                         S=\{x\in W:(1-P)x=DJPx\}.
\]
This is the kernel of a labeled operator. Its first projection is a
labeled isomorphism onto $W_0$.

\begin{corollary}\label{cor:code}
For the seven-reading space the same $S$ works over $\Q$ and $\Q_2$,
and separately for each central field action above. All old predicates
have constant images. The new images have rank $1/2$ and satisfy
\[
 d(C_F,C_G)=
 \begin{cases}
  0 & F/G\in K^\times,\\
  1 & F/G\notin K^\times .
 \end{cases}
\]
\end{corollary}
\begin{proof}
Each $F(U)$ is a labeled isomorphism for $F\ne0$.
Apply Theorem~\ref{thm:graph} and the rank formula.
\end{proof}
The comparison is internal to one field action at a time. It makes no
assertion about quotients of functions represented in two unrelated
actions. Within one action a proposed answer $G$ can be tested by
$r(C_F\cap C_G)$, equal to $1/2$ or zero. This is an identifiability
statement. It gives no finite search algorithm over all rational functions.

\section{A sharp error threshold at every rank}

In ordinary subspace codes the graph construction converts invertibility
of a difference to maximum distance \cite{koetter,silva}. The same
principle with arithmetic rank gives a sharp distinction here between
an unknown function and a corrupted observation.

\begin{theorem}\label{thm:error}
An observed arithmetic label $Y$ at distance strictly less than $1/2$
from some $C_F$ determines the class of $F$ uniquely. Every $U$-invariant
arithmetic label is at distance at least $1/2$ from each $C_F$.
For each $s\in[0,1]$ a single arithmetic label $Y_s$ of rank $s$
has distance exactly $1/2$ from every $C_F$ at once.
\end{theorem}
\begin{proof}
Uniqueness follows from the triangle inequality and the separation in
Corollary~\ref{cor:code}. If $UY=Y$, then $d(Y,C_F)=d(Y,C_{tF})$.
The two images have distance one, giving the bound. This applies to
every old unary predicate, including rank limits.

At depth $N$ use the kernel of multiplication by $2^{\lfloor Ns\rfloor}$
on $E_N$. Write $Y_s$ for its label. Its rank is $s$ by freeness.
The corresponding scalar sequence induces an operator on $W$ with
this kernel. Indeed, if its product with a representative has small
image, subtract one chosen preimage for each product value. The
correction also has small image. Multiplication by the scalar sequence
preserves every arithmetic label, and applying this to graphs gives
commutation with every labeled endomorphism.
In particular, $Y_s$ is invariant under all labeled automorphisms.

For the two complementary images $C_F,C_{tF}$, the scalar operator
preserves both. Hence its kernel splits as the direct sum of its
intersections with them. The map $U$ identifies those intersections
and preserves rank. Each has rank $s/2$, so
\[
                  d(Y_s,C_F)=s+1/2-2(s/2)=1/2 .
\]
The kernel depends only on $s$ and the depths.
\end{proof}

The case $s=1/2$ shows that even a prescribed output rank equal to that
of the true answer leaves the boundary ambiguous. The case $s=0$
and the invariant-label bound give the exact distance of $S$ to the
old unary observations whenever the zero label is included.

\section{A finite obstruction to separating many powers}

Write $\ell(H)=\log_2|H|$ for a finite abelian 2-group.
For subgroups of a nonzero group $E$ set
\[
 d_E(A,B)=\frac{\ell(A)+\ell(B)-2\ell(A\cap B)}{\ell(E)} .
\]
This normalization lets us compare arbitrary probes at the same depth.

\begin{proposition}
Suppose $2^NE=0$, $N>0$, and two automorphisms $A,B$ satisfy
$A-B=2^k C$ for an endomorphism $C$ and $0\le k\le N$. Every subgroup
$P$ satisfies $d_E(AP,BP)\le 1-k/N$.
\end{proposition}
\begin{proof}
Let $L$ be the image of $P$ under $C$ followed by quotient by $BP$.
Its length is at most both $\ell(P)$ and $\ell(E)-\ell(P)$.
The image of $AP$ modulo $BP$ is precisely $2^k L$. On a cyclic
factor of $L$ of order $2^j$, $j\le N$, its length drops to
$\max(j-k,0)\le (1-k/N)j$. Add over cyclic factors and use
$d_E(AP,BP)=2\ell(2^k L)/\ell(E)$.
\end{proof}

\begin{corollary}
At depth $N$ let $0<\delta\le1$. For one arbitrary subgroup of
$E_N$, at most $2^{\lfloor N(1-\delta)\rfloor}$ powers of $U_N$
can have pairwise image distances at least $\delta$.
\end{corollary}
\begin{proof}
Put $u=\lfloor N(1-\delta)\rfloor$. Exponents congruent modulo $2^u$
give maps whose difference is a multiple of $2^{u+1}$ already on
$v,f,r_0$. Congruence persists under exterior powers, tensor powers
and products. Since $u+1\le N$, the proposition bounds the distance by
$1-(u+1)/N<\delta$.
\end{proof}

For the sensor itself the finite distance can also be computed directly.
The two maps on the first half are $U_{1,N}^{-2a}T_N$ and
$U_{1,N}^{-2b}T_N$. Intersection of their graphs is a copy of the
kernel of their difference. Cancelling automorphisms gives the exact
distance
\[
 \frac{\ell\big(\im(U_{1,N}^{2(a-b)}-I)\big)}{\ell(W_{1,N})},
\]
where $W_{1,N}$ denotes the second half at depth $N$.
The finite bound concerns a collection of exponents that may vary
with depth. It is compatible with distance one for every fixed pair
of distinct exponents in the limit.

\section{Formal scope and provenance}

The following entry points are in the Gaussian source directory of
the accompanying archive. The rank and field results imported in
Section~\ref{sec:model} are essential to the application. The proof of
Theorem~\ref{thm:graph} works in any field with the stated data. The
formal Gaussian sensor uses the cubic substitution. We fix the
central action throughout each decoding experiment. A comparison of
different central actions would require additional intertwining data.
The Lean 4.37.1 package compares \texttt{gaussian\_probe} and replays
its supporting modules. The table gives names in the original development.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical role & Lean file or declaration\\
\midrule
Tensor splitting and intertwiner & \texttt{ProbeSlot}, \texttt{ProbeTensor}\\
Slope calculation and comparison & \texttt{ProbeRational}, \texttt{ProbeCode}\\
Concrete measurement & \texttt{ProbeSeven.seven\_probe}$^\ast$\\
Central coefficient extension & \texttt{ProbeUniversal.universal}$^\ast$\\
Sharp ambiguity & \texttt{ProbeRadius}, \texttt{ProbeSpectrum}\\
Finite bounds and graph distance & \texttt{ProbePacking}, \texttt{ProbeFiniteSensor}\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small $^\ast$File followed by declaration. Both declarations
belong to \texttt{Graviterra.Probe}.}

\paragraph{Authorship and AI use.}
Michael J Reale directed the research. ChatGPT Astra (AI) participated
in the mathematics, Lean formalization and manuscript preparation.
The supplied replay records concern formal statements. They do not
certify historical priority or constitute external review.

\end{document}